\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor,fancyhdr}
\usepackage[margin=1.04in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\definecolor{ink}{HTML}{182E43}
\definecolor{teal}{HTML}{10635E}
\definecolor{slate}{HTML}{455C6D}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Uniqueness of total variation extremals under a uniform derivative bound},
pdfauthor={Joshua Wicoff},pdfsubject={Sharp one-dimensional Sobolev inequalities},
pdfkeywords={total variation, Sobolev inequality, extremals, best L1 approximation}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\Pm}{\mathcal P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\begin{document}
\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink} Uniqueness of total variation extremals\\[3pt] under a uniform derivative bound\par}
\vspace{4pt}
{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad
\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small
\lead{Abstract}For every integer $n\ge2$, we prove uniqueness up to scale of the extremal for the total variation of a real function on $[0,1]$ subject to a uniform bound on its $n$th derivative and zero traces of orders $0$ through $n-1$ at both ends. Every maximizer also maximizes the uniform norm. This answers the $p=\infty$ part of Garmanova's question for inequality (1.4). The proof compares an arbitrary maximizer with a spline constructed by best $L^1$ approximation. Only the reference residual needs to be nonzero almost everywhere.
\par\endgroup
\sect{1}{The equality question}
Let $X_n$ consist of the real functions $f\in W^{n,\infty}(0,1)$ satisfying
\[
 f^{(j)}(0)=f^{(j)}(1)=0\qquad(0\le j<n).
\]
We use the continuous representatives of the lower derivatives. On the ball
$\mathcal B=\{f\in X_n:\norm{f^{(n)}}_\infty\le1\}$ put
\[
 A=\max_{f\in\mathcal B}\norm{f}_\infty,\qquad
 B=\max_{f\in\mathcal B}\int_0^1 |f'(x)|\,dx .
\]
Garmanova \cite[Theorems 8.5 and 8.6]{G} proved $B=2A$ and showed that the unique uniform extremal up to scale also attains the variation bound. Could a function with a lower peak attain the same variation by reversing direction several times? This is the remaining question for (1.4) at $p=\infty$ in \cite[p.~31]{G}.

Eriksson \cite[Theorem 1.4, pp.~4, 20]{E} treats $n=2$ by considering the intervals on which $f'$ has a fixed sign. His uniqueness result includes $p=\infty$. We give one argument for all orders, including $n\ge3$.

\lead{Theorem}For every $n\ge2$, the maximizers of either functional on $\mathcal B$ are exactly $F$ and $-F$, where $F\in X_n$ is determined by
\[
 F^{(n)}(t)=(-1)^n\sgn U_n(2t-1)\quad\text{a.e.},\qquad
 U_n(\cos\theta)=\frac{\sin((n+1)\theta)}{\sin\theta}.
\]
The function $F$ is positive inside the interval, symmetric about $1/2$, strictly increasing up to $1/2$ and strictly decreasing thereafter. In particular $B=2F(1/2)$.

\lead{Method}We adapt Garmanova's normalization, sign counting and comparison with a movable knot \cite[\S\S3--7]{G}. At this endpoint the dual equation permits an interval of derivative values wherever its residual vanishes. We prove a one-sided comparison that tolerates this ambiguity and places no bound on the number of reversals of the unknown function. The proof also recovers the sharp constant relation. We do not address $p=1$.

\newpage
\sect{2}{The dual equation and its boundary values}
Put $m=n-1\ge1$. Write $\Pm_j$ for the polynomials of degree at most $j$ and integrate over $[0,1]$ unless indicated otherwise. Define
\[
 Ju(x)=\int_0^x\frac{(x-t)^{m-1}}{(m-1)!}u(t)\,dt,\qquad
 R\sigma(t)=\int_t^1\frac{(x-t)^{m-1}}{(m-1)!}\sigma(x)\,dx .
\]
For $u=f^{(n)}$ we have $g=f'=Ju$ and $f(a)=\int S_a u$, where
$S_a(t)=(a-t)_+^m/m!$. The right traces require exactly $u\perp\Pm_m$, by integration against the powers of $1-t$ of degrees $0$ through $m$. Conversely these moments and $\norm{u}_\infty\le1$ suffice to reconstruct $f\in\mathcal B$ by integration from zero. In particular $\int g=0$.

The ball is compact in $C^{n-1}$ by successive integration and Arzel\`a--Ascoli. The limiting derivatives agree by integration, and the last one retains Lipschitz constant at most one. A smooth bump gives $A>0$, and the zero endpoint values imply $B\ge2A$. Both maxima require $\norm{u}_\infty=1$ by scaling.

\lead{Duality}For $T\in L^1$, Hahn--Banach on $L^1/\Pm_j$ gives
\[
 \dist_1(T,\Pm_j)=\sup_{\norm{z}_\infty\le1,\ z\perp\Pm_j}\int Tz .
 \tag{1}
\]
A best polynomial exists by finite dimensionality. Fix any variation maximizer. With $\sigma=\sgn g$ and $\sgn 0=0$, its $u$ attains $B$ in (1) for $T=R\sigma$, $j=m$, since $\int (R\sigma)z=\int\sigma Jz\le B$ for every competitor. For a best $P$ set $y=(R\sigma-P)/B$. Then $y\in W^{m,\infty}$ and
\[
 \norm y_1=1,\qquad uy=|y|\ \text{a.e.},\qquad
 (-1)^my^{(m)}=\lambda\sigma+\beta,\quad \lambda=1/B, \tag{2}
\]
where $\beta$ is constant. The product identity follows from $\int(|y|-uy)=0$.

\lead{Boundary identity}More generally let $h,Y\in W^{m,\infty}$ satisfy
\[
 \norm Y_1=1,\quad |h^{(m)}|\le1,\quad h^{(m)}Y=|Y|,\quad
 (-1)^mY^{(m)}=b\sgn h+d
 \tag{3}
\]
almost everywhere for constants $b,d$, with $h^{(j)}$ zero at both ends for $0\le j<m$. No mean condition is needed. Set $H=b|h|+dh$. Integration by parts gives $\int H=\int h^{(m)}Y=1$. Also $(|Y|)'=h^{(m)}Y'$ a.e., since $Y'=0$ a.e. on $\{Y=0\}$. For affine $\phi$, integration by parts $m-1$ times gives
\[
\begin{aligned}
 \big[\phi |Y|\big]_0^1-\phi' &=\int \phi Y'h^{(m)}\\
 &=(-1)^{m-1}\int h'\big(\phi Y^{(m)}+(m-1)\phi'Y^{(m-1)}\big)\\
 &=-\int\phi H'+(m-1)\phi'=m\phi'.
\end{aligned}
\]
Here $H'=(b\sgn h+d)h'$ a.e. and $\int h'Y^{(m-1)}=(-1)^{m-1}$. Thus $\phi=1,x$ yields $|Y(0)|=|Y(1)|=m+1$.

\newpage
\sect{3}{A one-sided comparison}
Continuity and (3) force $h^{(m)}$ to equal the sign of $Y$ almost everywhere near each endpoint. Integrating from the corresponding endpoint gives
\[
 h(x)=\sgn Y(0)\,\frac{x^m}{m!}\quad\text{near }0,\qquad
 h(x)=(-1)^m\sgn Y(1)\,\frac{(1-x)^m}{m!}\quad\text{near }1 .\tag{4}
\]
Apply this to $g,y$. Replacing $f,y,\beta$ by their negatives if necessary, arrange $y(0)=m+1$. Put $L=\lambda+\beta$.

\lead{Counting signs}An alternating sample of length $r$ consists of $r$ ordered interior points with nonzero values of alternating signs. For a merely measurable function we require those signs on ordered sets of positive measure, ignoring null sets. If an absolutely continuous function has an alternating sample of length $r\ge1$ and vanishes at $\nu$ endpoints, its derivative has a sample of length at least $r-1+\nu$ whenever this number is positive. Indeed, adjoin the zero endpoints to the sample. The successive increments alternate in sign, and each increment requires its sign on a set of positive measure in the intervening interval. For continuous intermediate derivatives we can select points in those sets.

\lead{Comparison lemma}Suppose a reference pair $h,Y$ satisfies (3) with the stated traces, $Y(0)=m+1$ and $Y\ne0$ almost everywhere. Put
\[
 v=g-h,\qquad w=y-Y,\qquad K=(-1)^m w^{(m)}.
\]
Let $\nu$ count the endpoints where $w=0$, so $\nu\ge1$. If $v$ has an alternating sample of length $r\ge1$, then $K$ has one of length at least $r+\nu$.

\lead{Proof}Where $Y>0$, we have $h^{(m)}=1$ almost everywhere. A strict difference then means $u<1$, which forces $y\le0$ by (2). Both $v^{(m)}$ and $w$ are negative there. The signs reverse where $Y<0$. This proves sign agreement almost everywhere on $\{v^{(m)}\ne0\}$, even if $y$ vanishes on a set of positive measure.

The two zero traces at each differentiation give at least $r+m$ samples for $v^{(m)}$, hence also for $w$. Differentiating $w$ once retains at least $r+m-1+\nu$ samples. Each of the next $m-1$ steps loses at most one. Multiplication by $(-1)^m$ preserves the count.\fin

\lead{Two consequences}If $K$ has one weak sign almost everywhere, then $v=0$. If $K\le0$ before one cut and $K\ge0$ after it, then a nonzero $v$ must have one weak sign and $\nu=1$. Indeed, $K$ then has no alternating sample of length three.

\lead{Counting zeros in the references}For a reference $h=J\sgn Y$ with the stated traces and piecewise polynomial $Y$ having finitely many zeros, $h$ is piecewise polynomial of degree exactly $m$ and has finitely many zeros. Suppose these divide the interval into $k$ nonzero pieces. On each piece $h'$ takes first the sign of $h$ and later its opposite on sets of positive measure. This gives at least $k$ sign changes, plus one at every same-sign adjacency of pieces. The remaining $m-1$ derivatives add at least $m-1$ changes by the two zero traces at each step.

\newpage
\sect{4}{Construction of the comparison functions}
\lead{Positive reference}Let $D=\dist_1(S_1,\Pm_{m-1})>0$. Choose a best $P_0$ and put
\[
 Y_0=(S_1-P_0)/D,\qquad h_0=J\sgn Y_0,\qquad L_0=1/D.
\]
As $Y_0$ is a degree $m$ polynomial with a null zero set, differentiation of the $L^1$ error in every polynomial direction gives $\sgn Y_0\perp\Pm_{m-1}$. Indeed the difference quotients are bounded by the absolute value of the direction. These moments give the required right traces of $h_0$. Thus (3) holds with $b=0$, $d=L_0$.

The top derivative $h_0^{(m)}$ changes sign at most $m$ times. The last count in \S3 forces $k=1$. Moreover $\int h_0=\int S_1\sgn Y_0=D$, so $h_0>0$ inside and $Y_0(0)=m+1$ by (4). If $L\le L_0$, then $K=\lambda\sigma+\beta-L_0\le0$ for this pair. The comparison lemma would give $g=h_0$, contradicting $\int g=0$. Thus $L>L_0$.

\lead{One interior knot}For $0<c<2$ put
\[
 E(a,c)=\dist_1(2S_a-cS_1,\Pm_{m-1}),\qquad M(c)=\min_{0\le a\le1} E(a,c).
\]
Both functions are continuous by norm continuity and compactness of the knot interval. Minimizing separately on the two sides can only reduce the error. The leading coefficients there, relative to $S_1$, are $2-c$ and $-c$. Rescaling an interval of length $\ell$ contributes $\ell^m$ from the leading term and $\ell$ from integration. Hence
\[
 D\big((2-c)a^{m+1}+c(1-a)^{m+1}\big)\le E(a,c),\qquad
 0<M(c)\le D\min(c,2-c), \tag{5}
\]
where the upper bound uses the endpoint knots.

No endpoint minimizes. At $a=0$ a best residual is $-cDY_0$, strictly negative near zero. For small $a>0$, adding $2S_a$ to this residual leaves it negative on $[0,a]$ and strictly decreases its norm. Reflection gives $E(a,c)=E(1-a,2-c)$, since the reflected kernel equals $(-1)^{m+1}(2S_{1-a}-(2-c)S_1)$ modulo $\Pm_{m-1}$, as seen by taking $m$ derivatives.

Fix a minimizing knot $a$ and a best $P\in\Pm_{m-1}$. Define
\[
 Y=(2S_a-cS_1-P)/M(c),\qquad h=J\sgn Y .
\]
Both pieces of $Y$ have degree $m$. Polynomial stationarity again gives both zero jets for $h$ through order $m-1$. At the joint minimum, varying $a$ with $P$ fixed gives $2h(a)=0$, since $\partial_a S_a$ is the kernel of $J$ at $a$. The difference quotients are bounded even for $m=1$, and the residual has only finitely many zeros, so dominated convergence applies.

The function $Y^{(m)}$ changes sign once, hence $Y$ has at most $m+1$ changes by \S3. The zero count for $h$ now gives $k\le2$. The interior zero at $a$ forces two pieces with opposite signs, since a same-sign adjacency would cost an extra change.

\newpage
\sect{5}{Matching the multiplier and proving uniqueness}
Integration by parts fixes the orientation of the two pieces.
\[
 1=\int Yh^{(m)}
 =\frac{(2-c)\int_0^a h-c\int_a^1 h}{M(c)}.
\]
Thus $h>0$ on $(0,a)$ and $h<0$ on $(a,1)$. We have $(-1)^mY^{(m)}=(\sgn h+1-c)/M(c)$, so (3) and (4) give $Y(0)=m+1$.

\lead{The size of the reference}We claim $M(c)\le2A$ for every $c\in(0,2)$. For each $t\in[0,1]$ consider all best approximants $Q\in\Pm_m$ to $2S_t$ in $L^1$. Write $Q=\gamma S_1+P$ with $P\in\Pm_{m-1}$. These sets of approximants are compact and convex, have closed graph by continuity, and are uniformly bounded since $\norm Q_1\le2\norm{2S_t}_1$.

The sets of $t$ admitting such a $Q$ with $\gamma\le c$ and with $\gamma\ge c$ are both closed by subsequence compactness. They cover the interval and contain $0$ and $1$, respectively, since the exact coefficients there are $0$ and $2$. Connectedness gives an intersection. Convexity at that point gives a best $Q$ with $\gamma=c$. At this $t$, (1) yields
\[
 M(c)\le E(t,c)=\dist_1(2S_t,\Pm_m)=2\max_{f\in\mathcal B}|f(t)|\le2A\le B .
\]

\lead{Matching}As $c\uparrow2$, (5) forces every minimizing knot $a$ to tend to one. Thus $Da^{m+1}\le M(c)/(2-c)\le D$ implies $(2-c)/M(c)\to L_0$. As $c\downarrow0$ the same quotient $(2-c)/M(c)$ tends to infinity by $M(c)\le Dc$. Since $L>L_0$, choose $c$ with $(2-c)/M(c)=L$ by continuity. For this reference, almost everywhere,
\[
 \begin{array}{ll}
 (0,a): & K=\lambda(\sigma-1)\le0,\\[3pt]
 (a,1): & K=\lambda\sigma+\beta+c/M(c)\ge L-2\lambda+c/M(c)
             =2/M(c)-2/B\ge0 .
 \end{array}
\]
If $v\ne0$, \S3 gives $\nu=1$ and one weak sign for $v$. If $v\le0$, then $g\le h<0$ near $1$. Formula (4) gives $y(1)=Y(1)$, contradicting $\nu=1$. If $v\ge0$, then $g\ge h>0$ on $(0,a)$, so $K$ vanishes there and is nonnegative throughout, again impossible. Thus $g=h$. As $\int g=0$, $f$ rises from zero and returns to zero with one peak. Hence $B=2\norm f_\infty=2A$. Conversely, any uniform maximizer has variation at least $2A=B$.

\lead{Uniqueness}Now $u=\sgn Y$ a.e. has at most $m+1=n$ switches. With fewer, a polynomial of degree at most $m$ with simple roots at the switches could be signed to pair positively with $u$, contradicting the moments. Thus $u=\sgn Q$ a.e. for a polynomial with these $n$ roots and leading coefficient $(-1)^n$, since $u$ starts positive. For two such choices $\int(u-\tilde u)(Q-\tilde Q)=0$ by the moments. Away from the finitely many roots, the integrand is strictly positive where the signs differ and zero where they agree. Thus $u=\tilde u$ a.e. Integration determines $f$.

\newpage
\sect{6}{The extremal and the equality cases}
\lead{Identification}The function $\omega(t)=(-1)^n\sgn U_n(2t-1)$ starts positive and has $n$ switches. To verify its moments, put $2t-1=\cos\theta$. For a polynomial $P$ of degree less than $n$, the factor
$\sin\theta\,P((1+\cos\theta)/2)$ is a linear combination of $\sin(k\theta)$ for $1\le k\le n$, by the product formula for sine and cosine. For each such $k$,
\[
 \int_0^\pi \sin(k\theta)\,\sgn\sin((n+1)\theta)\,d\theta=0 .
\]
Indeed the product is even. Over a full period of length $2\pi$, split the integral into $n+1$ equal parts. The sign factor repeats and the translated sines sum to zero by the geometric series. Thus $\omega\perp\Pm_m$. Normalizing its polynomial to leading coefficient $(-1)^n$ and applying the comparison at the end of \S5 gives $u=\omega$ almost everywhere.

Reflection about $1/2$ preserves the constraints, variation and positivity in the interior. Uniqueness therefore gives $F(1-x)=F(x)$ and places the single peak at $1/2$. This completes the proof.\fin

\lead{Example}For $n=2$ the second derivative switches at $1/4$ and $3/4$. On $[0,1/2]$ we have $F'(x)=\min(x,1/2-x)$, and $F'(1-x)=-F'(x)$. The area of the positive triangle is $1/16$, so $A=1/16$ and $B=1/8$.

\lead{Dual equality}For any measurable $\rho$ with $|\rho|\le1$, (1) gives
\[
 \dist_1(R\rho,\Pm_m)=\max_{f\in\mathcal B}\int\rho f'\le B .
\]
Equality holds exactly when $\rho=\pm\sgn F'$ almost everywhere. Indeed the maximum exists by compactness. Equality forces the maximizing function to be $F$ or $-F$ and forces $\rho$ to agree with the sign of its derivative wherever that derivative is nonzero, up to a null set. The converse follows by substitution.

\lead{Maximizing sequences}Suppose $f_j\in\mathcal B$ and $\int |f_j'|\to B$. Change signs so that $f_j(1/2)\ge0$. Every subsequence has a further subsequence converging in $C^{n-1}$ to a maximizer with this orientation. Hence $f_j\to F$ in $C^{n-1}$. Integrating on each of the finitely many constant pieces of $\omega$ gives $\int\omega f_j^{(n)}\to\int\omega^2=1$. Consequently
\[
 \norm{f_j^{(n)}-\omega}_1=1-\int\omega f_j^{(n)}\longrightarrow0 .
\]
Since the difference is bounded by two, convergence holds in every $L^q$ with $1\le q<\infty$.

\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical argument, internal checks and manuscript. The proof has not been independently verified by a human.\par\endgroup
\begingroup\footnotesize
\renewcommand{\refname}\endgroup
\end{document}